\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{113E57}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Limits of Subfunction Counts for the Minimum Circuit Size Problem},pdfauthor={Yan Ru Pei},pdfkeywords={Minimum Circuit Size Problem, subfunction counting, circuit complexity, nonuniform complexity, branching programs}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\color{ink}Limits of Subfunction Counts for the Minimum Circuit Size Problem}
\author{Yan Ru Pei\\[3pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\strut\href{https://doi.org/10.5281/zenodo.25695039}{https://doi.org/10.5281/zenodo.25695039}}
\begin{document}
\maketitle
\begin{abstract}
How much of the Minimum Circuit Size Problem can a lower bound see by
counting the functions that remain after most input bits have been fixed?
Let $N=2^n$, $s=n^a$ for fixed integral $a\ge2$, and $L=s\log_2 s$.
We construct a subset of the positive tables that preserves
$2^{\Omega(L)}$ distinct subfunctions on every set of
$\lceil Cs\log_2\log_2 s/n\rceil$ positions within each aligned block
of $2^{\lfloor\varepsilon n\rfloor}$ positions, for suitable constants
$C,\varepsilon>0$. All intermediate predicates preserve the same
witnesses. The subset admits linear-size circuits if
$\mathrm{NP}\subseteq\mathrm{P}/\mathrm{poly}$.
Unconditionally, a separate sparse predicate with linear-size circuits
has at least $2^{(1-o(1))L}$ subfunctions on every set of size between
$\lceil(\log_2 s)^2\rceil$ and $\lfloor N/(8L)\rfloor$.
\end{abstract}

\section{Introduction}
Fix all but a small set of bits in a truth table and vary the fixed
assignment. Even when the remaining positions occupy a tiny part of
the table, many distinct Boolean functions of those positions can
result. The classical method of Ne\v{c}iporuk converts such counts
into lower bounds in models that must pay separately for access to
different blocks. Unrestricted circuits can share computations between
the blocks.

Indirect storage access illustrates the difficulty. A designated
pointer block can realize every possible subfunction
\cite[Lemma 2.8]{beame}, and the corresponding circuit can have
linear size, as also verified in CSLib Frontier~\cite{isa}.
This leaves two questions. Can one obtain large counts simultaneously
on arbitrary sets of positions in a sparse predicate? Can one keep
the witnesses inside a genuine circuit-size test, with the same
acceptance and rejection decisions throughout every witnessing subcube?

Theorem~\ref{thm:interval} treats the second question for sets inside
aligned blocks. Its subfunction counts hold unconditionally for exact
decision. They persist if one discards many positive instances, retaining
a family with a linear-size membership test under the stated complexity
hypothesis. The family even includes every sufficiently low-weight
positive and carries a common distribution with exactly uniform
small marginals. In a related obstruction, the polynomial test of
Artsemyeu and CSLib Frontier~\cite{barrier} gives a sparse linear-size
predicate containing the quadratic probes used in a gate lower bound.
Here we require containment in the exact positive set and preservation
of whole subcubes of decisions.

Theorem~\ref{thm:abstract} gives an unconditional linear-size example
with large counts on arbitrary sets in a wide size range. It drops
the containment condition. Both constructions share the work of processing sparse data across exteriors. The first extracts an exceptional slice. The second uses a common linear summary. This explains why the subfunction counts by
themselves do not force separate gate costs for these tests.
\section{The interval of predicates}

Fix an integer $a\geq 2$. Throughout the paper logarithms are to base two, and
\[
 N=2^n,\qquad s=n^a,\qquad h=\log s,\qquad
 \ell=\log h,\qquad L=sh .
\]
We identify a string of length $N$ with the table of a Boolean function on
$n$ address bits. An \emph{inner circuit} computes the value at one address.
Inputs and fanout are free, and each binary AND, binary OR, unary NOT and
constant gate costs one. Write $Y$ for the set of tables computable by an
inner circuit of size at most $s$. An \emph{outer circuit} takes the entire
table as input and decides a predicate on tables. We count its binary AND
and OR gates, allowing free signs, unrestricted fanout and arbitrary depth.
All circuit bounds are nonuniform. We identify predicates with their
accepting sets.

For a set $T$ of positions and an assignment $e$ on its complement, the
\emph{residual} of $Z$ at $e$ is the Boolean function
\[
 Z_{T,e}(v)={\bf 1}\{e\cup v\in Z\},\qquad v\in\{0,1\}^{T}.
\]
We call $e$ an exterior and $v$ a completion. An aligned block of length
$2^k$ consists of the addresses with a common prefix of length $n-k$.
All the assertions below concern sufficiently large $n$.

\begin{theorem}\label{thm:interval}
There are constants $C>0$ and $\varepsilon>0$ such that, with
\[
 k=\lfloor\varepsilon n\rfloor,\qquad
 t=\left\lceil Cs\ell/n\right\rceil,\qquad K=n^{a+2},
\]
there is a family $F\subseteq Y$ with the following properties.
\begin{enumerate}
\item $F$ contains every table in $Y$ of Hamming weight at most $K$,
as well as both constant tables. It supports a probability distribution
whose marginal on every set of at most $\lfloor\log n\rfloor$ positions
is exactly uniform.
\item For every $t$-element subset $T$ of any aligned block of length
$2^k$, there is a collection $\mathcal E_T$ of exteriors for which the
functions $Y_{T,e}$, $e\in\mathcal E_T$, take at least $2^{\Omega(L)}$
distinct values as functions. Simultaneously for every $F\subseteq Z\subseteq Y$,
every such $T$ and every $e\in\mathcal E_T$,
\[
 Z_{T,e}=Y_{T,e}.
\]
\item If $\mathrm{NP}\subseteq\mathrm{P}/\mathrm{poly}$, then $F$ has
outer circuits of size $O(N)$. Unconditionally, the construction uses
$O(N)$ gates plus polynomially many copies in $n$ of circuits deciding
fixed $\Sigma_2^{\mathrm P}$ languages on inputs of length polynomial in $n$.
\end{enumerate}
\end{theorem}

In particular, the residuals are preserved on whole subcubes, including
their rejecting completions. The distribution in the first assertion can
be chosen once for the entire interval. The assertion concerns a distribution
supported on $F$ and leaves the uniform measure on $F$ unspecified.

We first construct the exteriors and identify the form of the tables in
their subcubes. We then give a membership test for a family containing all
the needed positive tables. The distinction between the inner and outer
gate conventions matters especially in the first step.

\section{Circuits at the exact threshold}

\subsection{Eliminating a pair of variables}

For a nonconstant function $f$ and a distinguished value $\delta$ of two
fresh bits, define a wrapper $W_\delta f$. It equals $f$ at $\delta$,
equals one at the bitwise complement of $\delta$, and equals zero at
the other two values. Two equality tests and a constant number of
additional gates implement the wrapper. Write $c(f)$ for minimum inner size.

\begin{lemma}\label{lem:pair}
For every nonconstant $f$,
$c(W_\delta f)\geq c(f)+3$.
\end{lemma}

\begin{proof}
Take a minimum circuit for $W_\delta f$ with fresh inputs $x,y$.
All gates reach the output. Set the pair to $\delta$ and mark every gate
directly using either input. Whenever a marked gate becomes constant,
mark all its users as well, propagating constants in topological order.
Every marked gate can be removed. A gate receiving a constant either
becomes constant or passes its remaining operand through. Constant values
needed in this procedure can be propagated all the way to their users,
and the final output is nonconstant, so no new constant gate is required.

Suppose at most two gates are marked. Both fresh variables are essential.
In fact, if one is held opposite to its distinguished value, toggling the
other changes the output for every assignment of the old inputs. In
particular, if a fresh input has a single use in a binary gate whose
other operand depends only on old inputs, that operand must always enable
the gate. Bypassing the gate would contradict minimality.

If no marked gate becomes constant, the two fresh inputs must occur in
separate binary gates, each with a single use of its fresh input. The
earlier gate has its other operand independent of the pair, giving the
contradiction just described.

Otherwise a marked gate becoming constant must have a user, since the
output stays nonconstant. There must be exactly two marked gates, the
first feeding the second and having no other user. If the first directly
uses both fresh inputs, their entire influence passes through one bit
depending only on the pair. This bit is the output of the first gate
if the second has no fresh input, and the output of the second gate
otherwise. Such a bit could select at most two functions of the old inputs,
whereas the wrapper selects three distinct functions $f,0,1$.
If the first directly uses only one fresh input, the second must use the
other along with the first gate's output. An additional old operand of
the first gate would again force that gate to be redundant by toggling.
In the remaining case the second gate conveys only one bit of the pair,
which is again impossible.
\end{proof}

We will also use the single-variable observation behind this proof.
Fixing an essential input in a circuit whose restricted function remains
nonconstant removes at least one gate by the same simplification. Indeed,
the input must feed a gate, since outputting the input itself would leave
a constant after restriction.

\subsection{Rows and inexpensive changes of address}

For now take any fixed $C\geq 1$ and $0<\varepsilon\leq 1/4$.
Fix $T$ as in Theorem~\ref{thm:interval}. The low $k$ address bits
specify a column. We identify $T$ with its $t$ columns, in increasing
order. Use the next $2m$ bits as two ordered banks of $m$ bits each, where
\[
 m=\left\lceil\sqrt{6L/t}\right\rceil,\qquad d=k+2m.
\]
We have $m=o(n)$, $d\leq n/3$ eventually, and $6L\leq m^2t=O(L)$.
The high $n-d$ bits index \emph{slices} of length $2^d$. Denote the
slice of the target block by $u$.

In each bank choose a polarity for each bit so that the target block
has relative value $(1,0,\ldots,0)$. These polarities define an address
convention. When implementing a decoder we pay for any needed negations.
A valid row has relative weight one in each bank. Order the $m^2$ valid
rows lexicographically by the locations of their two ones, starting with
row zero. A \emph{core} is a function on the $d$ low bits that vanishes
off valid rows and off the columns of $T$. It has a word of length $t$
on each valid row.

One may redirect any valid source row to any valid destination row at
constant cost while fixing the other valid rows and preserving invalidity.
Test the conjunction of the two relative bits selected by the source.
When this test succeeds, interchange the source and destination positions
in each bank. Otherwise leave the address unchanged. On valid rows precisely
the source passes the test. On invalid rows any swaps preserve the two
bank weights. The implementation uses at most four input negations to
read relative bits, a conjunction and its negation, four two-way selectors
of three gates each, and at most four output negations to restore raw
coordinates. The entire change therefore costs at most $22$ gates.

We also use a separate permutation $\pi$ that maps the target row to
any desired valid row. Complement the raw bits where the two row addresses
differ, at most four in all. This involution may move invalid rows. We
will apply it to the address of an entire core and undo it in the converse
argument.

\subsection{The number of programmable cells}

Use the first $2p$ bits of the slice index, in a fixed order, for
successive wrappers with distinguished values from $u$. Append each new
wrapper outermost. Denote the resulting function by $W_p f$, with
$W_0 f=f$. Set
\[
 P=\lfloor n/4\rfloor,\qquad r_p=n-d-2p,\qquad
 u_p=s-r_p+4,\qquad D=100.
\]
For $0\leq p\leq P$ let $\mathcal A_p$ consist of the nonconstant cores
$f$ satisfying $c(W_p f)\leq u_p$. As $u_{p+1}=u_p+2$,
Lemma~\ref{lem:pair} gives
\[
 \mathcal A_{p+1}\subseteq\mathcal A_p,\qquad
 f\in\mathcal A_{p+D}\ \Longrightarrow\ c(W_p f)\leq u_p-D
\]
whenever the indices are in range. Let $H(p,q)$ be the logarithm of
the number of different ordered lists of the first $q$ row words among
members of $\mathcal A_p$.

\begin{lemma}\label{lem:cells}
For an absolute constant $A_0$, uniformly for $0\leq p\leq P$ and
$2L\leq qt\leq 5L$,
\[
 L-A_0(1+C\varepsilon)s\ell\leq H(p,q)\leq L+A_0s .
\]
The lower cutoff on $n$ may depend on the fixed parameters.
\end{lemma}

\begin{proof}
First count inner circuits of size at most $s$ on at most $n$ inputs.
Starting at the output, discover reachable gates depth first, exploring
operands in order. Record a type at first discovery, numbering gates by
discovery order. Record a reference for a named input or a gate already
discovered. Of at most $2g$ operand slots for $g\geq 1$ reachable gates,
$g-1$ discover new gates. Thus at most $g+1$ references of
$\lceil\log(n+g)\rceil$ bits each suffice, in addition to $O(g)$ bits
for types and tags. Including outputs that are inputs and summing over
$g\leq s$ gives a logarithmic count at most $L+O(s)$, since $n\leq s$.
Here $u_p\leq s$ eventually, and fixing all wrapper bits to their
distinguished values recovers the core. This proves the upper bound.

For the lower bound we first construct a selector. On valid addresses
in the designated columns it outputs $it+j$, where $i$ is the relative
row number and $j$ is the column's zero-based ordinal in $T$. A separate
flag detects validity of both the row and the column. To handle arbitrary
columns, divide the column bits into chunks of width at most
$\lfloor h/4\rfloor$. Decode all assignments of each chunk by extending
prefix indicators one bit at a time. This costs
$O((1+k/h)s^{1/4})$ gates in total. Conjoin the corresponding indicators
for each of the $t$ designated columns. Their disjunction gives column
validity, and disjoining the indicators selected by each bit of the
ordinal gives its binary representation. These operations cost
$O(t(1+k/h+\log t))$ gates.

Decode each bank by tracking whether at least one and at least two ones
have been seen in a scan. Subset disjunctions of the relative bits give
the binary position of the one on valid inputs. The bank cost including
polarities is $O(m\log m+m)$. Form the row number and the cell number
by ordinary binary additions and multiplications on $O(h)$ bits at cost
$O(h^2)$. Indeed the largest cell number is below $m^2t=O(L)$.
Including the final validity test and $O(n)$ gates for the wrappers, the
total overhead is
\[
 O\bigl((1+C\varepsilon)s\ell/h\bigr)
\]
with an absolute implicit constant. In detail,
$tk/h\leq(C\varepsilon+o(1))s\ell/h$ and
$th=o(s\ell/h)$ for fixed $C$. The chunk decoders and bank and arithmetic
costs are $o(s\ell/h)$ since $n\leq\sqrt s$ and $h=\log s$.

It remains to store arbitrary prescribed bits on a long initial segment
of the selector range, returning zero beyond that segment. Put
\[
 B=2^{\lceil\log(h^2)\rceil},\qquad w=\lfloor h-4\ell\rfloor,\qquad
 R=B\left\lfloor\frac{L-A_1(1+C\varepsilon)s\ell}{B}\right\rfloor
\]
for a large absolute constant $A_1$. For large $n$ this is a positive
multiple $R$ of $B$ with $R\leq qt$. Use the grouping construction of Lupanov~\cite{lupanov}.
Arrange the $R$ cells in $R/B$
rows of width $B$, using the low $\log B$ selector bits for the position
within a row. Decode row and position indicators by prefixes, checking
excess high bits for zero. The row decoder can use
$\lceil\log(R/B)\rceil$ bits after this high-bit check and ignore unused
indices. The cost is $O(R/B+B+h)$.

Partition the $B$ positions into groups of width at most $w$. For each
group precompute the disjunction for every subset of its indicators.
Even forming the disjunctions separately costs $O(B2^w)$ gates in all.
For each row choose one disjunction per group according to its prescribed
bits, combine them by OR, and mask by the row indicator. Disjoin over
rows. Empty selections can use a shared zero gate. Free fanout gives
the bound
\[
 \frac{R}{w}+O(R/B+B+h+B2^w)
 \leq \frac{R}{h}+O(s\ell/h),
\]
since $B<2h^2$ and $2^w\leq s/h^4$. Choose $A_1$ large enough to
pay all the preceding overhead and the threshold offset $r_p-4$ out
of $s-R/h$. The resulting wrapped functions fit within $u_p$. Their
first $q$ rows retain all the programmed bits, so discarding constant
cores leaves at least $2^R-2$ distinct projections. Rounding $R$ costs
less than $B=o(s\ell)$ bits. Enlarging $A_0$ proves the claim.
\end{proof}

\subsection{Choosing a row and a wrapper level}

Average over the product of the integer ranges
$0\leq p\leq P-D$ and $2L\leq qt\leq 4L$. Write
\begin{align*}
 H(p,q+1)-H(p+D,q)
 &= H(p,q+1)-H(p,q)\\
 &\quad +H(p,q)-H(p+D,q).
\end{align*}
Both increments are nonnegative, by projection and nesting respectively.
For each $p$ the first telescopes over $q$, leaving a difference bounded
by the width of the interval in Lemma~\ref{lem:cells}, since $t=o(L)$.
For each $q$ the second telescopes separately in each residue class
modulo $D$ over $p$, leaving at most $D$ such differences. There are
$\Theta(L/t)$ choices of $q$ and $\Theta(n)$ of $p$. Thus the average
is at most
\[
 A_2(1+C\varepsilon)s\ell(t/L+1/n)
 \leq A_2(1+C\varepsilon)(\ell/h+1/C)t
\]
for an absolute constant $A_2$. Fix $C$ sufficiently large, then
$\varepsilon$ sufficiently small that $A_2(1+C\varepsilon)/C<1/20$.
Since $\ell/h\to 0$, we can choose $p,q$ with
\begin{equation}\label{eq:increment}
 H(p,q+1)-H(p+D,q)\leq t/10 .
\end{equation}
This choice may depend on $T$. The constants and the cutoff on $n$
are uniform over the target sets.

\section{Witness exteriors and their completions}

The repeated-block argument of Cheraghchi, Hirahara, Myrisiotis and
Yoshida~\cite[Theorem 26, Lemma 28 and Corollary 29]{chmy} for the
Minimum KT Problem uses copies of exterior words to bound collisions
between induced subfunctions. We apply this principle at an exact
circuit threshold. Redirection lets us copy a word at constant cost,
and the choice of wrapper level provides the needed gate slack.

For every distinct first-$q$ list in $\mathcal A_{p+D}$ choose one
representative $f$. Discard lists whose $qt$ entries are all equal,
losing at most two lists. Use the permutation $\pi$ described above to
map the target block to row $q$, the first row after the list. Form the
table of $W_p f$ with $\pi$ applied to the row address, masking the
output to zero unless the remaining $r_p$ high bits agree with $u$.
Restrict this table to the complement of $T$ to obtain the exterior
attached to the list. Take these exteriors as $\mathcal E_T$.

Every word in the list is an accepting completion for $Y$. Indeed, after
applying $\pi$, redirect row $q$ to the row of that word. This fixes
all other valid rows and leaves invalid rows invalid. Off the designated
columns both the old and the new core vanish. Where the mask fails or
a wrapper takes a nondistinguished value, the output is independent of
the core. Thus only positions in $T$ can change. To count gates, the mask
costs at most $r_p+2$, including the final conjunction. Conjoin all
positive literals and negate the disjunction of the raw variables needed
negatively, omitting empty groups. The permutation and redirection cost
at most $4+22$ together. Hence the resulting circuit costs at most
\[
 (u_p-D)+4+22+r_p+2\leq s .
\]

Conversely, changing the completion to any $v$ replaces exactly the
word in row $q$ of the underlying core by $v$. This is a statement
about the table, independent of how a circuit for it is implemented.
The permutation is bijective, the mask and all wrappers pass the core
on slice $u$, and all other slices are constant. The unchanged list
contains both bit values. If $Y$ accepts, take a circuit of size at
most $s$ for the completed table. Fix the mask bits to their required
values one at a time. Each is essential at its turn, since failure
forces zero and setting all remaining bits as prescribed exposes a one
in the list. The restriction always remains nonconstant. The observation
following Lemma~\ref{lem:pair} saves at least $r_p$ gates in all.
Undoing $\pi$ costs at most four gates. We recover the wrapped modified
core at cost at most $u_p$, so this core belongs to $\mathcal A_p$.

Let $J_0$ denote the number of retained lists. Each pair consisting
of a list and one of its accepting completions gives a different
first-$(q+1)$ list in $\mathcal A_p$. Consequently
\[
 J_0\geq 2^{H(p+D,q)}-2,\qquad
 \sum_{e\in\mathcal E_T}|\{v:Y_{T,e}(v)=1\}|\leq 2^{H(p,q+1)} .
\]
Different lists indeed give different exteriors, since the first $q$
rows are visible outside $T$ after undoing $\pi$. By
\eqref{eq:increment} and Lemma~\ref{lem:cells}, at least $J_0/2$
lists have at most $2^{t/10+2}$ accepting completions each.
For any one residual among these, every word in each of its originating
lists belongs to its accepting set. Even allowing repetitions, there are
at most $2^{(t/10+2)q}$ such ordered lists. The logarithm of the number
of different residuals is therefore at least
\[
 \log(J_0/2)-(t/10+2)q
 \geq (1-o(1))L-4L/10-o(L)=\Omega(L).
\]

We now describe a set of tables that contains all these subcubes for
all target sets at once. Let $\mathcal B$ consist of tables having
exactly one nonconstant slice, say $u$, of weight at most $K$. Require
also that for some $0\leq p\leq P$ every other slice have the constant
value prescribed by the wrappers and mask with distinguished index $u$.
Explicitly, failure of the mask gives zero. If the mask passes, inspect
the pairs from the outermost inward until the first nondistinguished
pair. The value is one exactly when that pair is the complement of its
distinguished value. Such a pair exists off $u$ when the mask passes.

For every $e\in\mathcal E_T$ and every completion, the preserved list
forces the distinguished slice to be nonconstant. Its support is confined
to at most $m^2t=O(L)\leq K$ positions, since the row permutation
preserves cardinality. The other slices have the prescribed values.
Thus every such completed table belongs to $\mathcal B$. In particular,
including $Y\cap\mathcal B$ in $F\subseteq Y$ ensures the full residual
equality in Theorem~\ref{thm:interval}. The definition of $\mathcal B$
uses neither a choice of $T$ nor a list of representatives.

\section{Outer membership tests}

\subsection{A linear map on sparse inputs}

Miltersen~\cite[Theorem 4]{milt} and Find et al.~\cite[Section 4.2,
Theorem 10]{find} give linear-size compression, including compression
by XOR circuits for low-weight inputs. For the distinction between
size and access to the description, compare Chen, Li and
Yang~\cite[Theorems 1.1 and 3.9]{cly}. We need both linear gate cost
and access to each column using polynomial advice in the address length.
We give the details of a common device for testing membership of a
sparse table and for constructing a distribution on positive tables.
All matrix operations in this section are over $\mathbb F_2$. A parity
of $j$ bits can be computed with $O(j)$ gates in either basis.

\begin{lemma}\label{lem:syndrome}
Let $1\leq K'\leq n^{O(1)}$ be integral, $\lambda=\lceil n/2\rceil$
and $M=2^\lambda$. There exist matrices $A$ of size $M\times N$ and
$B$ of size $4K'n\times M$ such that $A$ and $H=BA$ are each injective
on vectors of weight at most $K'$. Each column of $A$ is a sum of nine
unit vectors. Their indices and the entries of any column of $B$ can
be obtained from the column address in polynomial time with polynomial
advice in $n$. The map $x\mapsto Hx$ has outer size $O(N)$.
\end{lemma}

\begin{proof}
For each column of $A$, draw nine independent uniform indices in
$\{0,\ldots,M-1\}$, using $2K'$-wise independence across columns.
For a fixed selection of $j$ distinct columns, $1\leq j\leq 2K'$,
a zero sum forces every index among the $9j$ draws to occur an even
number of times. If $9j$ is even there are at most $(9j)^{9j/2}$
pairings and each prescribed pairing has probability $M^{-9j/2}$
of matching. A union bound over all selections gives failure probability
at most
\[
 \sum_{\substack{1\leq j\leq 2K'\\9j\ {\rm even}}}
 N^j(9j/M)^{9j/2}=o(1),
\]
since $N(18K'/M)^{9/2}=o(1)$. Fix a successful matrix $A$.
Each nonempty sum under consideration has support of size between
one and $18K'$. Choose the columns of $B$ as $18K'$-wise independent
uniform $4K'n$-bit strings. The image of each such sum is uniform,
so the probability of any failure is at most
$2K'N^{2K'}2^{-4K'n}=o(1)$. Fix a successful choice. Differences of
two distinct inputs of weight at most $K'$ have weight between one
and $2K'$, proving injectivity for both maps.

To implement independence of order $r$, evaluate a random polynomial
of degree at most $r-1$ over $\mathbb F_{2^n}$ on distinct field
elements given by the column addresses. On any $j\leq r$ addresses
the first $j$ coefficient columns of the evaluation matrix form an
invertible Vandermonde matrix, giving independent uniform outputs.
Use nine independent polynomials for $A$, truncating each output to
$\lambda$ bits, and $4K'$ independent polynomials for $B$, concatenating
their outputs. An irreducible binary polynomial of degree $n$ specifying
the field and all coefficients fit in polynomial advice. Ordinary field
arithmetic computes the indicated columns in polynomial time.

For the outer circuit, hardwire the incidences of $A$ and compute
row parities from at most $9N$ occurrences in total. The second map
costs $O(MK'n)=o(N)$ gates even by separate parities.
\end{proof}

A weight test on an $N$-bit vector also costs $O(N)$. Use a balanced
tree of binary additions, with $N/2^i$ sums of width $i+1$ at level $i$.
The gate count is bounded by a constant times
$N\sum_{i\geq 1}(i+1)/2^i$, plus the final comparison.

\subsection{Testing the two families of positive tables}

First consider
$\mathcal S=\{x\in Y:|x|\leq K\}$, where $|x|$ denotes Hamming weight.
Reject weights above $K$ and compute $Hx$ from Lemma~\ref{lem:syndrome}
with $K'=K$. A fixed predicate on $1^n$, the matrix advice and $Hx$
guesses a sorted list of at most $K$ distinct addresses and an inner
circuit of size at most $s$. It checks that the sum of the listed columns
of $H$ equals $Hx$. It then universally checks over all $n$-bit addresses
that the circuit outputs one exactly on the list. Each individual check
is polynomial in $n$ by the column description in the lemma. This gives
a $\Sigma_2^{\mathrm P}$ test on a polynomial-length input. Injectivity
forces any successful list to describe the actual table, and a table
in $\mathcal S$ supplies both witnesses.

Next consider $Y\cap\mathcal B$. Compute a nonconstancy flag for each
slice by testing for both bit values. Check that exactly one flag is
set, using a tree that tracks whether at least one and at least two flags
have appeared. Mask each slice by its flag and disjoin positionwise to
recover the exceptional slice. Disjunctions over flags whose indices
have a given bit set recover $u$. Together these operations cost
$O(N+n2^{n-d})=O(N)$ gates. For each possible $p$, check the prescribed
constant value of every other slice against its first bit, using the
already verified constancy. All these checks together cost at most
$2^{n-d}\mathrm{poly}(n)=o(N)$ since $d\geq k$.

Test the exceptional slice for weight at most $K$. Recover its list
of ones by computing running binary counts and, for each rank from
one to $K$, selecting the address of the one at that rank by masked
disjunctions. Keep the length of the list as well. Even with separate
comparisons for every rank and position this costs
$2^d\mathrm{poly}(n)=o(N)$ since $d\leq n/3$. For each matching $p$,
the data $1^n,u,d,p$ and the list specify the full table. At any address
one can evaluate the specified bit in polynomial time by consulting
the list on slice $u$ and applying the rule for constant slices elsewhere.
A second fixed $\Sigma_2^{\mathrm P}$ predicate guesses an inner circuit
of size at most $s$ and checks equality universally over addresses.
Disjoin the answers gated by the matching tests, subject to uniqueness
and the weight bound. Only polynomial-length descriptors enter the
quantified predicates. Fixed-width padding and hardwiring the rounded
layout parameters suffice for each $n$.

For completeness, under $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$
each such fixed predicate has polynomial-size circuits. Write it as
$\exists y\,\forall z\,R(x,y,z)$ with polynomially bounded, padded
witnesses and polynomial-time $R$. The language of pairs $(x,y)$
admitting a $z$ with $\neg R(x,y,z)$ belongs to $\mathrm{NP}$.
Take its polynomial-size circuit for the appropriate length. The
language of pairs $(x,D')$ asking whether some $y$ makes the supplied
circuit $D'$ output zero on $(x,y)$ is itself in $\mathrm{NP}$, by
direct circuit evaluation. Apply the assumption again and hardwire
the correct first circuit as $D'$. The resulting polynomial overhead,
even summed over the possible $p$, is $o(N)$.

\subsection{An exactly uniform law on small sets of positions}

Apply Lemma~\ref{lem:syndrome} afresh with $K'=\lfloor\log n\rfloor$.
With $r=4K'n$ define the linear space
\[
 \mathcal U=\{H^{\mathsf T}z:z\in\mathbb F_2^r\}.
\]
Every set of at most $K'$ columns of $H$ is linearly independent, since
no nonempty sum of that many columns vanishes. Thus uniform $z$ induces
the uniform distribution on the bits at any such set of positions.

Membership in $\mathcal U$ has outer size $O(N)$. Choose a basis of
the column space of $H$ from its columns. On the corresponding positions
of an input table, solve for one $z$ giving those bits by a fixed linear
right inverse, which exists by independence. This takes $O(r^2)$ gates.
Evaluate $B^{\mathsf T}z$ and then $A^{\mathsf T}(B^{\mathsf T}z)$
at cost $O(Mr+9N)$ and compare with the input. For a member of the
space, agreement on the basis forces agreement everywhere.

We verify that $\mathcal U\subseteq Y$ even for $a=2$. With $z$ fixed,
the inner circuit evaluates the nine indices for the queried address,
computes the corresponding nine columns of $B$, sums them and takes
the dot product with $z$. By the polynomial descriptions in the lemma,
Horner evaluation needs only $O((K')^2)$ field operations, and the
binary vector operations cost $O(r)$ gates.

For clarity, an $n$-bit field multiplication costs $O(n^{\log 3})$
charged gates. Using the three-product identity of Karatsuba and Ofman~\cite{kar}
for binary polynomial multiplication, split each operand
in half, padding to a power of two if necessary. Multiply the low parts,
the high parts, and the two sums of parts. Adding the first two products
to the third recovers the cross term. Recombination costs $O(n)$ gates,
giving the stated exponent by recursion. For reduction, write the
product $P_0=QG+R_0$ with $G$ the fixed monic modulus of degree $n$
and $\deg R_0<n$. Reverse coefficients using
$\operatorname{rev}_j U=X^j U(1/X)$. Then
\[
 \operatorname{rev}_{2n-2} P_0
 \equiv (\operatorname{rev}_{n-2} Q)(\operatorname{rev}_n G)
 \pmod{X^{n-1}} .
\]
The reversed modulus has constant term one. Multiply by its hardwired
inverse modulo $X^{n-1}$ to recover the reversed quotient, then multiply
back in the original order and add to $P_0$ to recover $R_0$. This uses
only a constant number of polynomial products. Hence the full inner
cost is $O(n^{\log 3}\log^2 n+n\log n)=o(n^2)$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:interval}]
Take
\[
 F=\mathcal S\cup(Y\cap\mathcal B)\cup\mathcal U\cup\{1^N\}.
\]
The zero table belongs to $\mathcal S$ and the one table uses one
inner gate. The latter can be recognized by a single tree of conjunctions.
The preceding tests give the asserted outer bounds. Every positive
completion of a witness exterior belongs to $Y\cap\mathcal B$, while
every negative completion lies outside $Y$. This proves the simultaneous
assertion for every intermediate predicate.
\end{proof}

\section{An unconditional example with arbitrary target sets}

We now retain the bound on the number of positive inputs and allow
their locations in the Boolean cube to be arbitrary. The construction
shares a single linear map across all choices of the exterior in each
of two orientations.

\begin{theorem}\label{thm:abstract}
There exists a predicate on $N$ bits of outer size $O(N)$ with at most
$2^{(1+o(1))L}$ positive inputs and at least $2^{(1-o(1))L}$ distinct
residuals on every set $T$ satisfying
\[
 \lceil h^2\rceil\leq |T|\leq\lfloor N/(8L)\rfloor .
\]
No inclusion in $Y$ is asserted.
\end{theorem}

\begin{proof}
Split the positions into two equal halves. In either orientation call
one half data and the other storage, and accept if either orientation
succeeds. Set
\[
 b=\lfloor h^2/2\rfloor,\qquad q=\lfloor L/b\rfloor,\qquad
 J=1+\lfloor N/(8L)\rfloor .
\]
Use $A$ from Lemma~\ref{lem:syndrome} with $K'=b$, restricting its
columns to the data half. Write $x$ for the data and require $|x|\leq b$.
Divide a prefix of storage into $J$ disjoint slots, each with $b+1$
marker bits, $b$ descriptions of nine $\lambda$-bit indices each,
and $q$ words of $b$ bits. This fits because the width
$b+1+9b\lambda+qb$ is $(1+o(1))L$, using $bn=o(L)$ for $a\geq2$.
Require exactly one nonzero slot, its marker all ones, and unused storage
zero. Interpret each description as the sum of the indicated nine unit
vectors in $\mathbb F_2^M$, giving columns $v_1,\ldots,v_b$.
The final test asks whether some stored word $w$ satisfies
\[
 Ax=\sum_{i=1}^b w_i v_i .
\]
For any descriptions, each word permits at most one data vector by
injectivity. The total number of accepted tables is at most
$2Jq\,2^{9b\lambda+qb}\leq 2^{(1+o(1))L}$.

Compute the weight test and $Ax$ once per orientation. Detect nonzero
slots, check uniqueness, and disjoin the slots positionwise to read the
selected slot, all in $O(N)$ gates including marker and padding checks.
For each of the $M$ rows, compare the described indices with that row
and form the indicated parities for every word. Comparing the results
with $Ax$ and disjoining over words costs, together with these operations,
$M\mathrm{poly}(n)=o(N)$ gates.

Given $T$, choose an orientation having at least $b$ target positions
in data. Fix $b$ of them in order. Some storage slot misses $T$ entirely,
since $J>|T|$. In that slot put the marker, the actual descriptions of
the $b$ chosen columns of $A$, and any $q$ distinct words. Set every
other exterior bit to zero. Restrict the remaining target positions
outside the chosen $b$ to zero as well. The opposite orientation fails
its weight test because the marker alone has $b+1$ ones. In the chosen
orientation, injectivity makes the restricted residual precisely the
membership test for the stored set of words. Distinct sets therefore
give distinct original residuals. Their number is at least
\[
 \binom{2^b}{q}\geq (2^b/q)^q=2^{(1-o(1))L},
\]
since $qb=L-O(b)$ and $\log q=o(b)$.
\end{proof}

In this example the exterior can specify many different lists, while
the circuit needs to process only one occupied slot per orientation.
Charging a separate computation of the data parities for each exterior
would count the same gates repeatedly.

\section*{AI assistance}
AI tools contributed to proof development, literature searches and drafting.
Separate AI agents reviewed the mathematical arguments. These reviews are
informal and do not constitute external peer review or a formal verification
of the theorems.

\end{document}